\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,geometry,xcolor,hyperref}
\definecolor{blueink}{HTML}{174C64}
\hypersetup{colorlinks=true,allcolors=blueink,pdfauthor={Sultan Zhanakhmetov},pdftitle={Non-holonomicity of continued fraction coefficients for binomially weighted Euler numbers}}
\newcommand{\E}{\mathcal E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem*{corollary}{Corollary}
\allowdisplaybreaks[2]
\title{\bfseries Non-holonomicity of continued fraction coefficients for binomially weighted Euler numbers}
\author{Sultan Zhanakhmetov}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the Hankel determinant quotients associated with the symmetric moments $4^{-j}\binom{2j+s}{s}E_{2j}$, where $E_{2j}$ are the signed secant numbers. For every integer $s\ge1$, no completion of these quotients on any infinite arithmetic progression is P-recursive, even if agreement is required only at sufficiently large indices with nonzero denominator. We prove a congruence at indices $(s+k)p-\lfloor s/2\rfloor$ that reduces the problem to two elementary moment functionals modified by a mass at zero. One block suffices for odd $s$. For even $s$, a dyadic comparison of adjacent Hankel determinants shows that one of the first three blocks suffices. A finite modular calculation is included in the proof.
\end{abstract}
\section*{Introduction}
The classical continued fraction of Stieltjes for the secant numbers has a quadratic coefficient sequence. We ask whether multiplying the moments by a binomial polynomial preserves even the weaker property of satisfying a linear recurrence with polynomial coefficients.
For an integer $s\ge0$ define $\E(e^{tx})=\operatorname{sech}(t/2)$, $T(f)=\E(f^{(s)}/s!)$ and $L(f)=L_s(f)=T(x^s f)$. With the convention $\operatorname{sech}t=\sum E_{2j}t^{2j}/(2j)!$, we have
\[
 L(x^{2j})=4^{-j}\binom{s+2j}{s}E_{2j},\qquad L(x^{2j+1})=0 .
\]
For any moment functional $M$ put
\[
 D_k(M)=\det(M(x^{i+j}))_{0\le i,j<k},\quad D_0=1.
\]\[
 h_k(M)=D_{k+1}(M)/D_k(M),\quad
 a_k(M)=-\frac{D_{k+1}(M)D_{k-1}(M)}{D_k(M)^2}.
\]
We use the last quotient only for $k\ge1$ with $D_k(M)\ne0$.

When all leading Hankel determinants are nonzero, the formal series $\sum_{i\ge0}L_s(x^i)z^{-i-1}$ has a continued fraction with denominators $z$, initial numerator one and successive partial numerators $a_j(L_s)$ with plus signs. Indeed, multiplication by $x$ in the monic orthogonal basis is tridiagonal with zero diagonal by symmetry and lower coefficient $h_j/h_{j-1}=-a_j$. Successive Schur complements in the formal resolvent give the fraction.
\begin{theorem}Let $s,h,b$ be positive integers. There is no sequence $u_n\in\C$ satisfying, for all sufficiently large $n$, a recurrence
\[
 \sum_{i=0}^{N}P_i(n)u_{n+i}=0,\quad P_i\in\C[n],\qquad (P_0,\ldots,P_N)\ne0,
\]
and agreeing with $a_{hn+b}(L_s)$ for every sufficiently large $n$ such that $D_{hn+b}(L_s)\ne0$.\end{theorem}
We call a sequence satisfying such a recurrence P-recursive. The proof uses 450 finite modular checks, with complete code in Appendix B.3. An arbitrary value may be assigned wherever a denominator vanishes. We leave open whether all these determinants are nonzero for every positive level. Appendix C gives the consequence for ordinary generating functions.
\sub{Background}Stieltjes' expansion \cite{stieltjes,han} yields $a_j(L_0)=j^2/4$ after rescaling and changing the signs of alternate even moments. Han also developed Hankel continued fractions in the presence of vanishing determinants and studied reductions over finite fields \cite{han,hanmod}. Our question concerns the original determinant quotients at their defined indices. Dilcher and Jiu \cite[(3.23)--(3.24)]{dj} give the level-one moments and the contracted recurrence used in Section 8. We derive it below to fix signs. For earlier divisibility results on Hankel determinants involving Euler numbers see Carlitz \cite{carlitz}. The change of the zeroth moment is a special case of the Uvarov modification \cite{delgado}.\par Arithmetic proofs of non-holonomicity include the use of Lucas congruences for lattice walks by Dumitra\c{s}cu and Suciu \cite[Theorem 8(iii)]{ds}. Related uses of large primes and Gram matrices appear in \cite{prev,poly}. Here the prime determines the location of a block. After reduction, its tail retains the parity of the level and acquires an explicit point mass. Sections 1--6 establish this transfer. Sections 7--11 treat the two tails and settle the odd levels. Sections 12--15 select a block for the even levels.\section{An arithmetic ladder of Hankel determinants}
Fix an odd prime $p$ and integers $s\ge1$, $k\ge1$, $s=2d+e$, $e\in\{0,1\}$. Put
\[
 q=s+k,\qquad r=q-d=\lceil s/2\rceil+k,\qquad n_k=qp-d .
\]
Recall the functionals
\[
 \E(e^{tx})=\operatorname{sech}(t/2),\quad
 T(f)=\E(f^{(s)}/s!),\quad L_s(f)=T(x^sf).
\]
In particular we have $L_0=\E$ and $L_1(f)=\E((xf)')$. We use $D_j(M)=\det(M(x^{a+b}))_{0\le a,b<j}$, $D_0=1$ and $\delta_0(f)=f(0)$, with
\[
 a_j(M)=-D_{j+1}(M)D_{j-1}(M)/D_j(M)^2\qquad(j\ge1,\ D_j(M)\ne0).
\]
Suppose $D_q(T)D_r(L_s)\ne0$. Let $Q,P$ be the monic polynomials of degrees $q,r$ orthogonal to all lower powers for $T,L_s$, respectively. Set
\[
 K=T(y^eQ^2),\quad U=L_s(P^2),\qquad
 \chi=(-1)^{(p-1)/2},\quad M_\chi=K L_e+\chi(U-K)\delta_0.
\]
\begin{lemma}For any such $p$ for which $D_q(T)$ and $D_r(L_s)$ are $p$-adic units, we have $D_{n_k}(L_s)\ne0$. For every $j\ge0$ the following congruence holds in $\Z_{(p)}$:
\[
 \boxed{\frac{D_{n_k+j}(L_s)}{D_{n_k}(L_s)p^{2rj}}\equiv D_j(M_\chi)\pmod p.}\tag{1}
\]
If $j\ge1$ and $D_j(M_\chi)$ is also a unit, then $a_{n_k+j}(L_s)$ is defined, integral at $p$ and congruent to $a_j(M_\chi)$ modulo $p$.\end{lemma}
If $K\ne0$, the right side of (1) has a factor $K^j$. The remaining determinant is that of level $e$ with added mass $\theta=\chi(U/K-1)$. The common scalar cancels in the coefficient quotient. Formula (1) itself allows either $K$ or $U$ to vanish.
\section{Local form and normalization}
Let $I=\{-(p-1)/2,\ldots,(p-1)/2\}$ and $\eta_b=(-1)^{b+(p-1)/2}$. Summing a geometric progression gives the centered form of the Euler polynomial multiplication formula \cite[24.4.20]{dlmf}
\[
 \sum_{b\in I}\eta_b e^{bt}=\frac{\cosh(pt/2)}{\cosh(t/2)},\qquad
 \E(f)=\sum_b\eta_b\E_y(f(b+py)).
\]
Apply this formula to $(x^s f)^{(s)}/s!$. The chain rule yields
\[
 L_s(f)=\sum_{b\ne0}\eta_b p^{-s}T_y((b+py)^sf(b+py))+\chi (L_s)_y(f(py)).\tag{2}
\]
All moments are integral at $p$ since $\E(y^{2a})=E_{2a}/4^a$ with integral Euler numbers, and divided differentiation introduces only integral binomial coefficients. Hence applying the functionals preserves coefficientwise estimates in every degree.
\sub{Normalization}
Let $J=\prod_{b\in I}(x-b)$ and $W=J^q/x^d$. The latter is monic of degree $n_k$. Write $m_b=q$ for $b\ne0$ and $m_0=r$. For a polynomial $F=WR$ with rational function $R$ set
\[
 \Phi_b(F)=y^{m_b}R(b+py)
 \left(\frac{J(b+py)}{pyJ'(b)}\right)^q,\qquad
 \omega_b=\eta_b J'(b)^{2q}.
\]
At nonzero nodes $\Phi_b(F)=(b+py)^d F(b+py)/(p^qJ'(b)^q)$, and at zero $\Phi_0(F)=F(py)/(p^rJ'(0)^q)$. Thus (2) gives the exact identity
\[
 \mathcal B(F,G):=p^{e-2r} L_s(FG)
 =\sum_{b\ne0}\omega_b T((b+py)^e\Phi_b(F)\Phi_b(G))
 +p^e\omega_0 L_s(\Phi_0(F)\Phi_0(G)).\tag{3}
\]
Indeed, $s-2d=e$ and $e-2r-s+2q=0$. These identities explain why the base level is independent of $k$.
\sub{Local expansion}
From $J\equiv x^p-x\bmod p$ we get $J'(b)\equiv-1$ and $J''(b)/2\equiv0$. Thus $\omega_b\equiv\eta_b$ and the parenthesized factor in $\Phi_b$ raised to the power $q$ is $1+O(p^2)$. Here $O(p^a)$ means membership in $p^a\Z_{(p)}$ coefficientwise.
\section{A basis adapted to the nodes}
\sub{Lower columns}
For $c\in I$ and $1\le a\le m_c$ take
\[
 E_{c,a}=W(x)\frac{p^a}{(x-c)^a}.
\]
These polynomials form a basis of the space of polynomials of degree below $n_k$ over $\Q$ by uniqueness of partial fractions after division by $W$. Section 2 gives
\[
 \Phi_b(E_{c,a})=
 \begin{cases}
 y^{m_b-a}+O(p^2),&b=c,\\
 p^a(b-c)^{-a} y^{m_b}+O(p^{a+1}),&b\ne c .
 \end{cases}\tag{4}
\]
Distinct nodes differ by units. In the second line we expand $(b-c+py)^{-a}$ to the required precision. There are exactly $(p-1)q+r=n_k$ basis elements.
\sub{Correcting the upper columns}
For $T$ we have $T(f(-y))=(-1)^sT(f(y))$, while $L_s$ is symmetric. Uniqueness gives $Q(-y)=(-1)^qQ(y)$ and $P(-y)=(-1)^rP(y)$. The coefficients are integral at $p$ by the unit assumptions. Write $Q_c=Q$ for $c\ne0$ and $Q_0=P$. Define
\[
 F_f=W f+\sum_{c,a} f(c)[y^{m_c-a}]Q_c\ E_{c,a}.
\]
Terms with $a=1$ vanish by parity. Corrections at other nodes are therefore divisible by $p^2$. At the same node, (4) replaces $y^{m_b}$ by $Q_b$ at order zero without a linear correction. For $f\in\Z_{(p)}[x]$ this gives
\[
 \boxed{\Phi_b(F_f)=f(b)Q_b+p f'(b)y^{m_b+1}+O(p^2).}\tag{5}
\]
For $f=x^i$ the degree is $n_k+i$ and the leading coefficient is one.
\sub{Two identities at odd levels}
When $e=1$ the matrix of $T$ vanishes at positions of even index sum. Its invertibility requires even $q$, hence odd $k$. In particular,
\[
 T(Q^2)=T(y^q Q)=0,\qquad T(y^{q+1}Q)=T(yQ^2)=K.\tag{6}
\]
The first two zeros follow by parity. The last equality follows from $\deg(y(y^q-Q))\le q-1$ and orthogonality. No odd-sized matrix of $T$ is inverted when $e=1$.
\section{The lower Gram matrix and the mixed columns}
Order the lower columns by putting the nonzero nodes first and the zero node last. Denote their Gram matrix for (3) and their pairings with the upper columns by
\[
 H=\begin{pmatrix} A&B\\ B^{\mathsf T}&C\end{pmatrix},
 \qquad \binom{X}{Y}.
\]
\sub{The lower block}
By (4), $A$ modulo $p$ is a direct sum of matrices $\eta_b b^e(T(y^{i+j}))_{i,j<q}$ with both index orders reversed. Thus $A^{-1}=O(1)$. In $B$ at least one column comes from a different node in every pairing, whence $B=O(p)$. In $C$ both columns are foreign to each nonzero node and their product is divisible by $p^2$. Therefore
\[
 C=p^e C_0+O(p^2),\qquad C_0=\omega_0(L_s(y^{2r-a-a'}))_{1\le a,a'\le r}.
\]
The matrix $C_0$ is invertible over $\Z_{(p)}$. Hence
\[
 S=C-B^{\mathsf T}A^{-1}B=p^e(C_0+O(p^{2-e})),\qquad S^{-1}=O(p^{-e}).
\]
This proves nonsingularity of $H$ over $\Q$ and $D_{n_k}(L_s)\ne0$. For $e=1$ the full matrix $H$ is not invertible over $\Z_{(p)}$.
\sub{Pairings with columns from nonzero nodes}
At the same node the leading term in $X$ is proportional to $T(y^{q-a}Q)=0$. At other nodes there is a factor $p^a$, with an extra $p^e$ at zero. Thus $X=O(p)$.
\sub{Pairings with columns from zero}
At zero the contribution to $Y$ is $O(p^{e+1})$ by $L_s(y^{r-a}P)=0$. Away from zero, for $a\ge2$ the estimate $O(p^2)$ suffices. For $a=1$ the contribution at $b\ne0$ is
\[
 p\omega_b b^{e-1}f(b)T(y^qQ)+O(p^2).
\]
This suffices when $e=0$. For $e=1$ the coefficient of $p$ vanishes by (6) separately at every nonzero node. We obtain
\[
 \boxed{X=O(p),\qquad Y=O(p^{1+e}).}\tag{7}
\]
\section{Two Schur complements}
Let $Z$ denote the matrix of (3) on $F_1, F_x,\ldots,F_{x^{j-1}}$. Eliminating $A$ and then $S$ gives
\[
 Z_{\rm eff}=Z-X^{\mathsf T}A^{-1}X
 -(Y-B^{\mathsf T}A^{-1}X)^{\mathsf T} S^{-1}(Y-B^{\mathsf T}A^{-1}X).
\]
The first correction is $O(p^2)$. Since $B^{\mathsf T}A^{-1}X=O(p^2)$, the second has order at least $2(1+e)-e=2+e$. Thus $Z_{\rm eff}=Z+O(p^2)$ in both parities. At odd levels a term of order $p$ could survive without (6).
\sub{Leading form}
Put $h=fg$. For $e=0$ each nonzero node contributes $\eta_b K h(b)$ modulo $p$ by (3) and (5). For $e=1$ the constant term vanishes identically since $T(Q^2)=0$. The linear term modulo $p^2$ is
\[
 p\eta_b\left[h(b)T(yQ^2)+b h'(b)T(y^{q+1}Q)\right]
 =p\eta_b K(xh)'(b).
\]
At zero the contribution in both cases is $p^e\chi U h(0)$ modulo $p^{e+1}$. Since $(xh)'(0)=h(0)$, the summation formula of Section 2 gives
\[
 p^{-e}Z_{\rm eff}(f,g)\equiv
 K L_e(h)+\chi(U-K)h(0)=M_\chi(h)\pmod p.
\]
\sub{Determinant ratios}
The squared determinant of the lower change of basis cancels in the ratio of the full and lower determinants. The upper columns are monic in consecutive degrees. Scaling the form contributes $p^{(e-2r)j}$. Thus
\[
 p^{(e-2r)j}\frac{D_{n_k+j}(L_s)}{D_{n_k}(L_s)}
 =\det Z_{\rm eff}.
\]
Dividing by $p^{ej}$ proves (1). When $D_j(M_\chi)$ is a unit, use (1) at $j-1,j,j+1$ in the definition of $a_{n_k+j}$. All powers of $p$ cancel. The neighboring determinants need not be units. $\square$

\section{Transferring a recurrence}
\sub{A mass on the input side}
We need a variant of (1) for repeated transfer. Put $L=L_s+\lambda\delta_0$, $\lambda\in\Q$ and $M=L_s+\chi\lambda\delta_0$. Use $L$ on the left of (1) and replace $L_s$ by $M$ in the hypotheses and definitions at zero. Exclude also primes dividing the denominator of $\lambda$.
In (2) the term $\lambda f(0)$ is absorbed into $\chi M_y(f(py))$ because $\chi^2=1$. Only the last functional in (3) changes. It remains symmetric. Sections 3--5 use only integrality at $p$, symmetry and invertibility at size $r$ for this functional. Thus for $K\ne0$ the tail is
\[
 L_e+\theta\delta_0,\qquad \theta=\chi\left(\frac{h_r(M)}{K}-1\right).
\]
\sub{Rational coefficients}
Given a P-recursive completion, take every second term if necessary to obtain an even step $H$. Indeed, on a tail all shifts lie in the span of finitely many initial shifts over $\C(n)$, so the even shifts are linearly dependent as well. Reindexing gives, on a class $n\equiv r_*\bmod H$, a recurrence $\sum_{i=0}^N p_i(n)a_{n+iH}=0$ for all large $n$ with all entries defined. The coefficients may be taken in $\Q$. For a fixed degree bound, the rational system for the coefficients has the rank of a finite subsystem and therefore admits a nonzero rational solution.

Only rows with all entries defined are used in this argument. The order-zero case passes directly to every subprogression.
\sub{Fixing the residue class}
Suppose $K D_q(T)D_r(M)\ne0$ and all tail determinants are nonzero. Choose infinitely many primes of the required sign in one class modulo $H$. Both signs occur infinitely often. For $\chi=-1$ consider $4P-1$, and for $\chi=1$ consider $(2P)^2+1$, where $P$ is the product of a putative finite list.
For each fixed $j\ge1$ in the class given by $qp-d+j\equiv r_*\pmod H$ with original residue $r_*$, (1) ensures all entries are defined for sufficiently large selected $p$. Since $n_k+j\equiv j-d\pmod p$, reduction gives over $\Q$
\[
 \sum_{i=0}^{N} p_i(j-d)a_{j+iH}(L_e+\theta\delta_0)=0.\tag{8}
\]
Indeed the same rational sum vanishes modulo infinitely many primes. Translation of the polynomial argument is invertible. Equation (8) holds from the first positive $j$ in the chosen class because the threshold for $p$ may be chosen anew for each $j$.
\section{The level-zero tail with positive mass}
For $s=2d$ it suffices to find a block with $K D_q(T)D_r(L_s)\ne0$ and $U\ne K$. With $\lambda=0$ choose $\chi$ so that $\theta=\chi(U/K-1)>0$.
\sub{The base functional}
For $G(x,u)=\exp(2x\operatorname{arctanh}u)/\sqrt{1-u^2}$ one has $\E(G(x,u)G(x,v))=(1+uv)^{-1}$. Thus the monic polynomials $P_j=j!2^{-j}[u^j]G$ have squared norms $(-1)^j(j!)^2/4^j$ and $a_j(\E)=j^2/4$. Set $c_m=\binom{2m}m^2/16^m$, $S_m=\sum_{k=0}^m c_k$ and $S_{-1}=0$. In the orthogonal basis the rank-one determinant identity yields
\[
 D_j(\E+\theta\delta_0)/D_j(\E)=1+\theta S_{\lfloor(j-1)/2\rfloor}
\]
by evaluation of $P_j(0)$. All these determinants are nonzero. Applying (1) at three sizes gives $a_{n_k+j}(L_s)\equiv a_j(\E+\theta\delta_0)$ for fixed $j\ge1$ and sufficiently large $p$.
\sub{Distinct poles}
Write $R_m=(1/\theta+S_{m-1})/c_m\sim m\log m$ by Stirling's formula. For $l\ge0$ put $B_l=\sum_{i=0}^{l-1}c_{m+i}/c_m\in\Q(m)$. The ratio of the modified coefficient to the original one at $j=2(m+l)$ equals $(R_m+B_{l+1})/(R_m+B_l)$, and at $j=2(m+l)+1$ it is the reciprocal. In this notation $l=iH/2$ for the $i$th shift of (8), with $j=2m$ or $2m+1$ before shifting. For a fixed parity the poles of the different shifts are distinct since the $B_l$ increase strictly. Hence a nontrivial linear combination with polynomial coefficients in $m$ is nonzero as a rational function of $m,R$ with $R$ treated as an indeterminate. After clearing denominators it cannot vanish at $R=R_m$ for infinitely many $m$. The monomials $m^iR_m^j$ have distinct pairs $(i+j,j)$, and the lexicographically largest pair dominates.

This rules out (8). At zero mass the tail $j^2/4$ itself satisfies a linear recurrence. Sections 12--15 therefore establish a strict inequality of norms at one of three blocks.
\sub{Odd levels}
For odd $s$ the base level in (8) is one. Sections 8--10 will rule out a recurrence even when $\theta=0$. For $\theta>0$ we return to zero mass by iterating Section 6. Mass always denotes the coefficient of $\delta_0$ regardless of the signs of the other moments.
\section{Orthogonal polynomials at level one}
Put $y=x^2$, $\mathcal M(q)=L_1(q(x^2))$ and
\[
 F_j(y)=\prod_{i=1}^j(y-(i-1/2)^2),\qquad
 G_j(x)=(x-j-1/2)F_j(x^2).
\]
Factoring gives $G_j(x+1)+G_j(x)=2xF_j(x^2)$. The exponential identity defining $\E$ gives $\E(h(x+1)+h(x))=2h(1/2)$. Differentiating the identity for $G_j$ and applying the functional, we obtain
\[
 \mathcal M(F_j)=G_j'(1/2)=(-1)^j(j!)^2 .
\]
For $j=0$ this is one. For $j\ge1$ the derivative equals $-j\prod_{i=2}^j[-i(i-1)]$.
\sub{Monic polynomials}
Let $q_{-1}=0$ and
\[
 q_n(y)=\sum_{j=0}^n c_{nj}F_j(y),\qquad c_{nj}=\binom nj(n!/j!)^2.
\]
Then $\mathcal M(q_n)=(n!)^2\sum_j(-1)^j\binom nj=0$ for $n\ge1$. Multiplication by $y$ gives
\[
 q_{n+1}=(y+2n^2+2n+3/4)q_n-n^4q_{n-1}.\tag{9}
\]
Indeed, for $0\le j\le n$ divide the coefficient of $F_j$ by $c_{nj}$ to reduce the claim to
\[
 \frac{(n+1)^3}{n+1-j}
 =\frac{j^3}{n+1-j}+j^2+j+1+2n(n+1)-n(n-j),
\]
while for $j=n+1$ both leading coefficients are one. By (9), for $i<n$ the polynomial $y^i q_n$ is a combination of $q_k$ with $k>0$. For $i=n$ the coefficient of $q_0$ equals $\prod_{k=1}^n k^4$. Hence the $q_n$ are orthogonal and $\mathcal M(q_n^2)=(n!)^4$.
\sub{Values at zero}
Write $J_n=q_n(0)/(n!)^2$. Then $J_0=1$, $J_1=3/4$ and
\[
 (n+1)^2J_{n+1}=(2n^2+2n+3/4)J_n-n^2J_{n-1}.
\]
For $b_j^*=\binom{2j}j/4^j$ set $H(z)=\sum(b_j^*)^2z^j$. Then
\[
 J(z)=\sum J_j z^j=(1-z)^{-1/2}H(z).
\]
Indeed, coefficient comparison gives $z(1-z)H''+(1-2z)H'-H/4=0$. Substituting $H=(1-z)^{1/2}J$ gives $z(1-z)^2J''+(1-z)(1-3z)J'+(z-3/4)J=0$, which is equivalent to the recurrence. Every $J_j$ is strictly positive by convolution.

\section{Determinants and iterated transfer}
Let $A_n=\det(\mathcal M(y^{i+j}))_{i,j<n}$ and $B_n=\det(\mathcal M(y^{i+j+1}))_{i,j<n}$. By Section 8,
\[
 A_n=\prod_{k<n}(k!)^4,\qquad B_n=(-1)^n q_n(0) A_n.
\]
The first formula uses (A.6) for two cells of contents zero and one. The second identity follows by expanding the monic polynomial determinant along its last row at $y=0$. Since $D_{2n}=A_n B_n$ and $D_{2n+1}=A_{n+1}B_n$, all leading Hankel determinants for $L_1$ are nonzero. Substitution gives
\[
 a_{2n-1}(L_1)=n^2 J_n/J_{n-1},\qquad a_{2n}(L_1)=n^2 J_{n-1}/J_n.\tag{10}
\]
In the monic orthogonal basis for $L_1$ the even polynomials are $q_n(x^2)$ and the odd ones vanish at $x=0$. The rank-one determinant identity gives, for $T\ge0$,
\[
 \frac{D_j(L_1+T\delta_0)}{D_j(L_1)}
 =1+T S_{\lfloor(j-1)/2\rfloor},\qquad S_i=\sum_{k=0}^i J_k^2,\quad S_{-1}=0.
\]
Thus every leading determinant remains nonzero for positive mass.

\sub{Reduction to zero mass}
Suppose a nontrivial recurrence with rational polynomial coefficients holds on a class of even step $H$ for $L_1+t\delta_0$, where $t\in\Q$ and $t>0$. Apply Section 6 with $s=k=1$, $d=0$, $q=r=2$, $\chi=1$ and $\lambda=t$. The matrix of order two for $T$ has zero diagonal and off-diagonal entries one. Since $T(y^3)=-3/4$, we find $Q=y^2+3/4$ and $K=T(yQ^2)=25/16-9/16=1$. At zero we have
\[
 D_2(M)=-3(1+t)/4,\quad P=y^2+\frac{3}{4(1+t)},\qquad
 U=\frac{25}{16}-\frac{9}{16(1+t)}.
\]
The new mass is therefore
\[
 t'=U-1=\frac{9t}{16(1+t)},\qquad 0<t'\le\frac9{16}t .
\]
Each iteration of (8) preserves the same polynomials since $d=0$. The step is unchanged. Choose a residue class that recurs infinitely often. Section 6 gives each transferred identity at every positive index of the corresponding class. Fixing one such index and taking the limit along these iterations gives the same recurrence at $t=0$. Indeed, each entry is rational in the mass and regular at zero by the determinant formula above. Section 10 rules this out.
\section{The unmodified level-one tail}
Put $W_n=nJ_n-(n-1/2)J_{n-1}$. Section 8 gives
\[
 \sum_{n\ge1}W_nz^n=(1-z)^{-1/2}(1-z)zH'(z).
\]
The coefficients of $(1-z)zH'(z)$ are
\[
 d_k=k(b_k^*)^2-(k-1)(b_{k-1}^*)^2=(b_{k-1}^*)^2/(4k)=O(k^{-2}).
\]
Their sum telescopes to $\lim k(b_k^*)^2=1/\pi$ by Stirling's formula. For $k\le n/2$ the ratios $b_{n-k}^*/b_n^*$ are uniformly bounded and tend to one for each fixed $k$. By dominated convergence this part of the convolution for $W_n/b_n^*$ tends to $1/\pi$. The remainder is $O(n^{-3/2}\sum_{j\le n/2}b_j^*)=O(n^{-1})$. Hence
\[
 \frac{J_n}{b_n^*}-\frac{J_{n-1}}{b_{n-1}^*}
 =\frac{W_n}{n b_n^*}\sim\frac1{\pi n},\qquad
 \frac{J_n}{b_n^*}\sim\frac{\log n}{\pi}.
\]
With $R_n=J_n/J_{n-1}$ this gives
\[
 Y_n=n(R_n-1+1/(2n))=W_n/J_{n-1}\sim 1/\log n .
\]
If $R_n$ satisfied a nonzero polynomial relation over $\C(n)$ along an infinite subsequence, the invertible substitution and clearing of denominators would give one for $Y_n$. Among the monomials $n^iY_n^j$ the unique one with largest $i$ and then smallest $j$ dominates. This is impossible.
\sub{Why the relation from shifts is nontrivial}
Here $L_t$ denotes a linear form. Start with $L_{-1}=1$ and $L_0=R$, and express $J_{n+t}/J_{n-1}$ as a linear form $L_t(R)$ over $\Q(n)$ by Section 8. Evaluating (9) at zero and dividing by $((n+t+1)!)^2$ gives the limiting recurrence $L_{t+1}=2L_t-L_{t-1}$. As $n\to\infty$ with $t$ fixed, the form tends coefficientwise to $(t+1)R-t$. Thus the roots of the forms $L_t$ for $t\ge0$ are pairwise distinct over $\Q(n)$.
For even step the shift $iH$ corresponds to $t=iH/2$. By (10), at odd indices the ratios are $L_t/L_{t-1}$ and at even indices they are $L_{t-1}/L_t$, with nonzero factors $(n+t)^2$. In each group the finite poles are distinct and the numerators do not vanish there. In the first group $t=0$ gives the polynomial $R$, which cannot cancel any other pole. If only that term remains, it is itself nonzero. Thus the proposed recurrence gives a nontrivial algebraic relation for $R_n$ along an infinite progression, a contradiction.

\section{The first block for odd levels}
\sub{The determinant at zero for either parity}
Let $s=2d+e$, $e\in\{0,1\}$ and $r=\lceil s/2\rceil+1$. Multiplying row and column $i$ by $2^i$ gives
\[
 2^{r(r-1)}D_r(L_s)=H_{r_0}^{(0)}H_{r_1}^{(1)},\qquad
 r_0=\lceil r/2\rceil,\quad r_1=\lfloor r/2\rfloor,
\]
where $H_j^{(a)}=\det(a^*_{u+v+a})_{u,v<j}$ and $a^*_i=\binom{s+2i}{s}E_{2i}$. The matrix splits by parity with identical row and column permutation signs. To apply Theorem 2 of Appendix A, observe that
\[
\begin{array}{c|cccc}
 s\bmod4&0&1&2&3\\\hline
 2r_0-d&2&2&1&3\\
 2r_1-d&0&2&1&1
\end{array}
\]
In every case $d\ge r_i-1$, so both factors are nonzero. For $q=s+1$ the matrix of $T$ has ones on the antidiagonal and zeros before it, so $D_q(T)=\pm1$.
\sub{The norm away from zero at odd levels}
Put $s=2m-1$, $q=2m$ and $r=m+1$. Define
\[
 \sum_{i\ge0}\beta_i z^i=\left(\sum_{i\ge0}L_s(x^{2i})z^i\right)^{-1},
 \qquad Q(y)=\sum_{i=0}^{m}\beta_i y^{2m-2i}.
\]
Since $T(y^{s+2i})=L_s(x^{2i})$ and the lower powers vanish, for $1\le j\le m$ we have
\[
 T(y^{2j-1}Q)=\sum_{i=0}^{j}\beta_i L_s(x^{2(j-i)})=0.
\]
Even powers give zero by parity. This identifies $Q$ with the polynomial of Section 1. By (6) and the next convolution identity,
\[
 K=T(y^{2m+1}Q)=-\beta_{m+1}=-4^{-m-1}[z^{m+1}]
 \left(\sum_{i\ge0}a_i^* z^i\right)^{-1}\ne0
\]
by Appendix B. Choose $\chi$ with $\theta=\chi(U/K-1)\ge0$. All tail determinants are nonzero by Section 9. Equation (8) contradicts Sections 9--10 even when $U=K$. This proves Theorem 1 for every odd $s$, including $s=1$.
\section{Choosing a block for even levels}
Now $s=2d\ge2$ and $L=L_s$. Recall $h_j(M)=D_{j+1}(M)/D_j(M)$ whenever the denominator is nonzero. Index the blocks $k=1,2,3$ by $i=k-1$.
\sub{A finite alternative}
For $i=0,1,2$ set
\[
 r_i=d+1+i,\quad q_i=2d+1+i,\quad U_i=h_{r_i}(L),\quad K_i=h_{q_i}(T).\tag{11}
\]
It suffices to find an index $i$ such that
\[
 D_{r_i}(L)D_{q_i}(T)K_i\ne0,\qquad U_i\ne K_i.\tag{12}
\]

For $e=0$ the norm $K$ of Section 1 equals $h_q(T)$ by a Schur complement. Both initial determinants are nonzero by Section 11. Section 7 gives the sufficiency of (12). We may pass to the next block when $U_i=K_i\ne0$, since both next determinants are then nonzero. We verify this before each transition. For instance, at $s=2$ we have $U_0=K_0=39/16$, $U_1=-1541/128$ and $K_1=-16$. The second mass is $-507\chi/2048$.
\sub{Three norms away from zero}
Let $n=d+1$, $a_j^*=\binom{2d+2j}{2d}E_{2j}$, $A(z)=\sum a_j^*z^j$ and $b_j=[z^j]A^{-1}$. A hat denotes multiplication of $U_i,K_i$ by $4^{n+i}$. Then
\[
 \widehat K_0=-b_n,\quad \widehat K_1=-b_{n+1},\quad
 \widehat K_2=-b_{n+2}+b_{n+1}^2/b_n .\tag{13}
\]
Indeed, rescale $T$ to $T^*(f)=4^{-d}T(f(2x))$. Its moments are obtained by prepending $2d$ zeros to $a_0^*,0,a_1^*,0,\ldots$. At size $q_0+j$ reversing columns gives the matrix $(c_{j+a-b})$, with $c_{2k}=a_k^*$ and all other $c$ zero. This is a minor of a lower triangular Toeplitz matrix of size $q_0+2j$ with rows starting at $j$ and the first $q_0+j$ columns, indexed from zero. By Jacobi's identity the complementary minor of the inverse is $\det(\tilde b_{q_0+j+a-b})_{a,b<j}$ with $\tilde b_{2k}=b_k$ and the remaining entries of the sequence zero. The sign is $(-1)^{j(q_0+j)}=1$. For $j=0,1,2,3$ the minors are respectively $1,b_n,-b_n b_{n+1}, b_{n+1}(b_{n+1}^2-b_n b_{n+2})$. Accounting for reversal proves (13).
\section{Dyadic valuations of the norms}
Write $v=v_2$ and $v(0)=+\infty$. In Sections 13--15 the letter $e$ indexes the parity block of a determinant. Appendix A proves the difference and minor estimates used here, writing $a_j$ for $a_j^*$. Put
\[
 C(z)=(1+z)^{-d-1} A(z/(1+z)),\quad h_j=[z^j]1/C(z).
\]
We have $C_0=1$, $C_1=-2(d+1)^2$ and
\[
 v(C_j)\ge j+v((d+1)\cdots(d+j))\ge j+v(j!).
\]
Thus $v(h_j)\ge j$ by convolution. If $d$ is even then $v(h_j)=j$, since $v(C_1)=1$ whereas for $i\ge2$ we have $v(C_i)>i$, leaving just one term of minimal valuation in the convolution. Also
\[
 1/A(z)=\sum_{i\ge0}h_i z^i(1-z)^{n-i}.
\]
Consequently $b_n$ is odd, $b_{n+1}=h_{n+1}$ and $b_{n+2}=h_{n+1}+h_{n+2}$. Thus
\[
 v(\widehat K_0)=0,\quad v(\widehat K_1)\ge n+1,
\qquad d\text{ even}\Rightarrow v(\widehat K_1)=v(\widehat K_2)=n+1.\tag{14}
\]
For odd $d$ Appendix B proves nonvanishing of $b_{n+1}$. The third norm is unnecessary for odd $d$.
\sub{Norms at zero}
Let $H_r^{(e)}=\det(a_{i+j+e}^*)_{i,j<r}$, $e=0,1$. For $n+i=2k+e$ the parity decomposition gives
\[
 \widehat U_i=H_{k+1}^{(e)}/H_k^{(e)}.
\]
Put $R=r-1+e$ and
\[
 P_r^{(e)}=\prod_{j=0}^{r-1}\frac{j!(d+e+j)!}{(R+j)!(d-j)!},\qquad
 L_r^{(e)}=(-1)^{r(r-1)/2}H_r^{(e)}/P_r^{(e)} .
\]
If $0\le 2r-d\le3$ and $d\ge r-1$, Appendix A gives $v(L_r^{(e)})=0$. In particular $D_n(L)\ne0$ since the sizes of its two parity blocks are $\lceil n/2\rceil,\lfloor n/2\rfloor$. The matrix of $T$ of order $q_0$ is nonsingular by its unit antidiagonal and the preceding zeros.
\section{Reduction to one exceptional residue class}
For $n+i=2k+e$ let $B_i$ be the ratio $P_{k+1}^{(e)}/P_k^{(e)}$. Telescoping gives
\[
 B_i=\frac{k!(d+e+k)!(e+k-1)!}{(d-k)!(e+2k)!(e+2k-1)!}.
\]
Let $n=2l+e_0$, $\tau=v(l)$ and $T_l=l!(3l)!/(2l)!^2$. Then
\[
 \begin{array}{c|cc}
 & B_0 &B_1/B_0\\\hline
 d=2l-1&2T_l/3&3l/(2(2l+1))\\
 d=2l&T_l(3l+1)/(2l+1)&l/(2(2l+1))
 \end{array}
\]
For $d=2l$ we also have $B_2/B_1=(3l+2)/(2(2l+3))$.
\sub{First block}
If $U_0\ne K_0$ we are done. Otherwise $v(B_0)=0$ by Section 13 since both normalized determinants are units. Now $D_{n+1}(L)$ and $D_{q_0+1}(T)$ are nonzero and $v(B_1)=\tau-1$.
\sub{Second block for odd $d$}
Here $k=l$ and $e=1$, and the two blocks have $2r-d=1,3$. Thus $v(\widehat U_1)=\tau-1<n+1\le v(\widehat K_1)$. Apply (12) with $i=1$.
\sub{Second block for even $d$}
Here $k=l+1$ and $e=0$. The normalized denominator is a unit. In the numerator $r=l+2$ and $2r-d=4$. By the lemma in Section 15,
\[
 v(L_r^{(0)})=\begin{cases}0&\tau<2,\\2-\tau&\tau>2.\end{cases}
\]
Therefore outside $\tau=2$ the valuation of $\widehat U_1$ is $\tau-1$ or $1$, strictly less than $n+1$. If $\tau=2$ and $U_1=K_1$ then $v(L_r^{(0)})=n$ by (14).
\sub{Third block}
In the last case $l\equiv4\bmod8$, $n=2l+1\ge9$, and both next denominators are nonzero. Section 15 gives $v(L_r^{(1)})=1$. Here $k=l+1$, $e=1$ and $v(B_2)=v(B_1)=1$. Consequently,
\[
 \boxed{v(\widehat U_2)=2<n+1=v(\widehat K_2).}
\]
Thus (12) holds by the third block at the latest.
\section{Adjacent determinants in the exceptional case}
\begin{lemma}Let $d=2l$, $r=l+2$ and $\tau=v(l)$. The estimates of Section 14 for $L_r^{(0)}$ hold outside $\tau=2$. If $\tau=2$, then
\[
 L_r^{(1)}-L_r^{(0)}\equiv2\pmod4 .
\]
\end{lemma}\sub{Row estimates}
By Appendix A the contribution of a diagram of area $N>0$ with contents $c=j-i$ has valuation at least
\[
 s_2(N)+\sum_c v((r-c)(R+c))-\sum_{c>0}v(d+1-c).
\]
In a row whose nonnegative contents are $0,\ldots,L$ the even denominators are $2(r-j)$ with $j=(3+c)/2$ for odd $c>0$. When $L\ge2$ we have $2\le j\le L$, and $R,\ldots,R+L$ supply enough factors of two. The factor $r$ at $c=0$ remains available. At $L=0$ there is no loss. A row with $L=1$ is unique if present, since the last contents strictly decrease.
For $e=0$ the factor ratio for the cells of contents zero and one in that row is $r^2(r-1)^2/d$. For $\tau<2$ its valuation is nonnegative. For $\tau\ge2$ it is $1-\tau$. If there is a second row, the cell $c=-1$ supplies the unused factor $R-1=l$, offsetting the loss. Thus apart from the shape $(2)$ all nonempty contributions are even. When $\tau=2$ they are multiples of four, since there is either a surplus from $c=-1$ or an unused even $r$ in the only ordinary row.
\sub{The exceptional shape $(2)$}
Its contribution is
\[
 Z_e=(C_1^2-C_2)\frac{r(r-1)R(R+1)}{2(d+1)d},\quad
 C_1^2-C_2=\frac{2(d+1)(d^3-5d^2-14d-6)}3 .
\]
The first formula uses (A.6) for two cells of contents zero and one. The second identity follows from $E_2=-1$ and $E_4=5$. When $\tau\ge2$ the parenthesis has valuation two, so $v(Z_0)=2-\tau$. When $\tau>2$ this is the unique minimum. When $\tau<2$ the general row bound above gives evenness for this shape as well. When $\tau=2$ both $Z_e$ are odd and $Z_1/Z_0=(r+1)/(r-1)\equiv3\bmod4$. It remains to check the other diagrams for $e=1$.
\sub{The case $e=1$ and $r\equiv6\bmod8$}
Now $R=r$ and the row with $L=1$ loses exactly one factor of two. At height at least three the cell $c=-2$ supplies unused factors $r+2,r-2$ with combined valuation at least five. At width at least three the first row retains $r$, and among $R,\ldots,R+L$ the factor $r+2$ is divisible by eight, supplying two more factors of two. Thus in either case the total valuation is at least two.
At width one the first cell gives $r^2$. The single row of width two was evaluated above. At width and height two the possibilities are $(2,2)$ and $(2,1)$. In the former case the second row retains $r^2$, which suffices. In the latter $N=3$ and the determinant $Q=C_2C_1-C_3$ has valuation at least four by Section 13. We use the exact denominator. For $(2,1)$ the hook product is $3$, so
\[
 v\left(\frac{Q}{3}\frac{r^2(r-1)^2(r+1)^2}{(d+1)d(d+2)}\right)
 \ge4+2-3-1=2 .
\]
Thus all contributions except the empty shape and $(2)$ are multiples of four for both values of $e$. The difference is $Z_1-Z_0\equiv2\bmod4$, proving the lemma. $\square$
\sub{Numerical illustration}
For $d=8$, $l=4$, $r=6$ direct evaluation gives $L_6^{(0)}\equiv36$ and $L_6^{(1)}\equiv22\pmod{64}$. This checks the lemma independently of whether the first two pairs of norms agree.
\sub{Completion of the proof of Theorem 1}
For odd levels Section 11 gives the first admissible block. For even levels Sections 12--15 give a block with nonzero mass. At every transition the preceding nonzero norms ensure invertibility of both new matrices. In either case the block is fixed before the primes are chosen. Section 6 transfers the proposed recurrence to a class of positive indices on which Section 7 or Sections 9--10 exclude it. This applies to every step and starting index. \hfill$\square$
\appendix\section{Dyadic estimates for Hankel blocks}\subsection{Finite differences}
Here $d=\lfloor s/2\rfloor$ for either parity, $s_2(j)$ denotes the binary digit sum, and $a_j=\binom{2j+s}{s}E_{2j}$, $v=v_2$, $f(k)=v_2(k!)$, $F(d,r,e)=v_2(P_r^{(e)})$ as in Section 13.
Write $\Delta g(j)=g(j+1)-g(j)$ and use rising factorials $(x)_l=x(x+1)\cdots(x+l-1)$, $(x)_0=1$. For $e_j=E_{2j}$ we prove
\[
 v_2(\Delta^i e_0)\ge i+v_2(i!)\qquad(i\ge0).\tag{A.1}
\]
\sub{Expansion in powers of the hyperbolic secant}
Let $Y=\operatorname{sech}t$ and $\partial=d/dt$. Differentiating twice and using $\tanh^2t=1-Y^2$ gives
\[
 (\partial^2-1)Y^{2j+1}=4j(j+1)Y^{2j+1}-(2j+1)(2j+2)Y^{2j+3}.
\]
On the other hand $\Delta^i e_0=((\partial^2-1)^iY)(0)$. Put
\[
 H_l(j)=[z^l]\prod_{k=0}^{j}(1-k(k+1)z)^{-1}.
\]
With $j$ increases and $l=i-j$ unchanged powers, the factors from the increases give $(-1)^j(2j)!$. Distributing the $l$ unchanged steps among $0,\ldots,j$ contributes $4^lH_l(j)$. Since $Y(0)=1$,
\[
 \Delta^i e_0=\sum_{j=0}^i(-1)^j(2j)!\,4^{i-j}H_{i-j}(j).\tag{A.2}
\]
\sub{Divisibility}
For $l>0$ we claim
\[
 v_2(H_l(j))\ge v_2((j+1)_l)-l.\tag{A.3}
\]
Indeed, $H_0=1$ and $H_l(j)-H_l(j-1)=j(j+1)H_{l-1}(j)$ for $j\ge1$, with $H_l(0)=0$. Induction and polynomial summation give a polynomial in $j$ of degree $\le3l$. The difference equation thus holds identically. Substitution of $j=0$ gives $H_l(-1)=0$. Then at $j=-1,\ldots,-(l-1)$ use the zeros of $H_{l-1}$ from the previous step. We obtain $H_l(-1)=\cdots=H_l(-l)=0$.
For $j\ge0$ the integer $H_l(j)$ is divisible by $2^l$ by definition since each $k(k+1)$ is even. Thus $H_l(x-l)/2^l$ is integer-valued at every integer $x\ge0$ and vanishes for $0\le x<l$. Its Newton expansion uses only indices from $l$ through $3l$ with integer coefficients.

\subsection{From Euler numbers to the binomial model}
Thus $H_l(j)=2^l\sum_{k=l}^{3l} c_k\binom{j+l}{k}$ with $c_k\in\Z$. Use
\[
 \binom{j+l}{k}=\frac{(j+1)_l}{k(k-1)\cdots(k-l+1)}\binom{j}{k-l}.
\]
The valuation of the denominator is $l+s_2(k-l)-s_2(k)\le2l$. Indeed, $0\le k-l\le2l<2^{l+1}-1$, so $s_2(k-l)\le l$. This proves (A.3).
The term in (A.2) with $i=j+l$ has valuation at least
\[
 j+v_2(j!)+2l+v_2((j+1)_l)-l=i+v_2(i!).
\]
For $l=0$ equality holds for the individual term. This proves (A.1).
\sub{Odd factors}
Separating odd and even factors of the binomial coefficient gives
\[
 a_j=\binom{d+j}{j}w(j),\quad w(j)=E_{2j}W(j),\quad
W(x)=\prod_{\substack{1\le u\le s\\u\ {\rm odd}}}(1+2x/u).
\]
For each integer $j\ge0$ we have $v_2(\Delta^l W(j))\ge l+v_2(l!)$. The coefficient of $x^k$ contains $2^k$, and the difference of order $l$ of a monomial is divisible by $l!$ by expansion in falling factorials. For $k<l$ the difference is zero. The Leibniz formula
\[
 \Delta^i w(0)=\sum_{j=0}^i\binom ij(\Delta^j e_0)(\Delta^{i-j}W)(j)
\]
gives the same lower bound $i+v_2(i!)$. Thus
\[
 C_i=\binom{d+i}i\Delta^i w(0),\qquad
 \boxed{v_2(C_i)\ge i+v_2((d+1)_i)},\qquad C_0=1.\tag{A.4}
\]
\sub{Transforming the moments}
For $A(z)=\sum_{j\ge0}a_jz^j$ and $C(z)=\sum_{i\ge0} C_i z^i$, Newton interpolation of $w$ and binomial convolution give
\[
 A(z)=(1-z)^{-d-1}C(z/(1-z)).
\]
Indeed $\binom{d+j}j\binom ji=\binom{d+i}i\binom{d+j}{j-i}$. All operations are formal.

\subsection{Expansion of a Hankel block}
\begin{theorem}Let $e=0,1$, $r\ge1$, $d\ge r-1$ and $0\le2r-d\le3$. Then
\[
 v_2\det(a_{i+j+e})_{i,j<r}=F(d,r,e).
\]
It suffices that $A$ have the form in Appendix A.2 with (A.4) and $C_0=1$.\end{theorem}
\sub{Coefficient extraction}
Apply unitriangular differencing to rows and columns. The entry becomes $\Delta^{i+j}a_e$. The series for $\Delta^k a_0$ is $(1+z)^{-1}A(z/(1+z))=(1+z)^d C(z)$. Since $\Delta^ka_1=\Delta^ka_0+\Delta^{k+1}a_0$, for either $e$ we have $\Delta^k a_e=[z^{k+e}](1+z)^{d+e}C(z)$.
Put $R=r-1+e$, $D=d+e$, so $D\ge R$. After reversing the rows the determinant is, up to sign,
\[
 \det([z^{R-i+j}](1+z)^D C(z))_{1\le i,j\le r}.
\]
This is the determinant of a product with entries $\binom D{k-i}$ and $C_{R+j-k}$ for $1\le k\le R+r$. Out-of-range binomial coefficients and coefficients with negative indices are zero.
\sub{Cauchy--Binet expansion}
Choices $1\le k_1<\cdots<k_r\le R+r$ correspond to lists $R\ge t_1\ge\cdots\ge t_r\ge0$ via $k_j=R+j-t_j$. Put $N=\sum t_j$. We obtain a sum of $P_t Q_t$ with
\[
 P_t=\det\left(\binom D{k_j-i}\right)_{i,j=1}^r,\qquad
 Q_t=\det(C_{t_i-i+j})_{i,j=1}^r .
\]
At $t=0$ we have $Q_0=1$. Draw the list as cells $(i,j)$ with $1\le j\le r$ and $1\le i\le t_j$. The content is $c=j-i$.
In each nonzero term of $Q_t$ the sum of the indices $t_j-j+\pi(j)$ equals $N$. When $t_j\ge j$ the index is at least $t_j-j+1$. By (A.4) this supplies all factors $d+1,d+2,\ldots,d+1+t_j-j$ in column $j$. Hence
\[
 v_2(Q_t)\ge N+\sum_{c\le0}v_2(d+1-c).\tag{A.5}
\]
Sums and products over $c$ count each cell separately.

\subsection{The exact binomial minor ratio}
For $x_j=k_j-1$ take out of column $j$ of $P_t$ the factor $D!/(x_j!(D+r-1-x_j)!)$. The remaining polynomial is
\[
 (x_j)_{\underline{i-1}}\,(D+r-1-x_j)_{\underline{r-i}},
 \qquad (x)_{\underline l}=x(x-1)\cdots(x-l+1).
\]
This identity includes zero entries. The degrees are at most $r-1$, so the polynomial determinant is a constant times the Vandermonde in $x_j$. Setting $x_j=j-1$ gives determinant one in the original minor, so the constant is nonzero. At $t=0$ comparison with this specialization gives
\[
 P_0=\prod_{i=0}^{r-1}
 \frac{i!(D+i)!}{(R+i)!(D-R+i)!}
 =\prod_{i=0}^{r-1}\frac{i!(d+e+i)!}{(e+r-1+i)!(d-i)!}.
\]
In the last product the denominators $(D-R+i)!$ were reversed. Thus $v_2(P_0)=F(d,r,e)$.
\sub{Cell factors}
Put $y_j=t_j+r-j$ and
\[
 H_t=\frac{\prod_{j=1}^r y_j!}{\prod_{i<j}(y_i-y_j)}.
\]
The Vandermonde in $P_t/P_0$ contributes $\prod_{i<j}(y_i-y_j)/(j-i)=\prod_c(r-c)/H_t$ since $\prod_{i<j}(j-i)=\prod_j(r-j)!$. The ratio of extracted factorials in column $j$ gives $\prod_{i=1}^{t_j}(R+j-i)/(D-R+r-j+i)$. Since $D-R+r=d+1$,
\[
 \boxed{\frac{P_t}{P_0}=\frac{1}{H_t}
 \prod_c\frac{(R+c)(r-c)}{d+1-c}.}\tag{A.6}
\]
All factors are positive. We need only that $N!/H_t$ is integral. Indeed,
\[
 1/H_t=\det\left(1/(t_i-i+j)!\right)_{i,j=1}^r,
\]
where reciprocal factorials of negative integers are zero. Multiplication of row $i$ by $y_i!$ yields falling factorials of degrees $r-j$ and the corresponding Vandermonde. Multiplying by $N!$ turns each nonzero determinant term into an integral multinomial coefficient. Hence $v_2(H_t)\le v_2(N!)$.

\subsection{The leading term cannot cancel}
Combine (A.5) and (A.6). Only positive contents remain in the denominator of the cell product. Consider a row with positive contents $1,\ldots,L$. It also has a cell of content $0$. Put $\alpha=2r-d\in\{0,1,2,3\}$. We claim
\[
 v_2\left(\prod_{c=1}^L(d+1-c)\right)
 \le v_2\left(\prod_{c=0}^L(r-c)(R+c)\right).\tag{A.7}
\]
Each even denominator has the form
\[
 d+1-c=2(r-j),\qquad j=(\alpha+c-1)/2.
\]
The indices $j$ are distinct integers between $0$ and $L$. For $L\ge2$ the upper bound follows from $(L+2)/2\le L$, and for $L=1$ only $\alpha=0,2$ yield an even denominator. Thus all factors $r-j$ are covered by the product of $r-c$ along the row. At most $\lceil L/2\rceil$ factors of two remain. Among the $L+1$ consecutive numbers $R,\ldots,R+L$ there are at least $\lfloor(L+1)/2\rfloor=\lceil L/2\rceil$ even ones. In such a row $R\ge1$. This proves (A.7).
\sub{Conclusion}
Different rows use disjoint cells. Numerator factors from negative contents may be discarded. For every nonempty list, hence for $N>0$, we obtain
\[
 \boxed{v_2(P_t Q_t/P_0)\ge N-v_2(N!)=s_2(N)\ge1.}
\]
Thus the Cauchy--Binet sum divided by $P_0$ equals one modulo $2$. Row reversal does not affect the valuation. This proves Theorem 2.\hfill$\square$
\section{Nonvanishing of a reciprocal coefficient}\subsection{Truncation}

We prove nonvanishing of $b_n=[z^n]A(z)^{-1}$, where $A(z)=\sum_{j\ge0}\binom{s+2j}{s}E_{2j}z^j$ and $n=\lfloor s/2\rfloor+2$. We need every odd $s$ (Section 11) and $s\equiv2\pmod4$ (Section 13). Up to 600 we use Appendix B.3. Suppose $s\ge601$ and $a=s+1$. Then $2n=a+2$ or $a+3$. Rescale the variable by setting
\[
 F(z)=A\left(-\frac{\pi^2z}{4a^2}\right)=\sum_{j\ge0}f_jz^j,\qquad
 f_j=c_j P_j,\qquad P_j=\prod_{i=0}^{2j-1}(1+i/a).
\]
Here $c_j=[z^j]\sec(\pi\sqrt z/2)$, so $c_0=1$ and for $j\ge1$
\[
 c_j=\frac4\pi\sum_{l\ge0}\frac{(-1)^l}{(2l+1)^{2j+1}},\qquad
 1-3^{-2j-1}\le\frac{\pi c_j}4\le1 .
\]
To see this integrate $\sec(\pi u/2)/u^{2j+1}$ over the square with sides $\Re u,\Im u=\pm2N$. The secant is bounded on the boundary, the integral tends to zero and residues at opposite odd integers agree. This also fixes the Euler number signs. For all $j$ we have $1\le c_j<1.28$.
\sub{Inverting a finite initial segment}
Write $l=\lfloor n/2\rfloor$, $P(z)=\sum_{j=0}^l f_jz^j$ and $S(z)=\sec(\pi\sqrt z/2)$. On $|z|\le1/2$ the arithmetic--geometric mean inequality for $j\le l$ gives $P_j\le(1+(2j-1)/(2a))^{2j}\le1.58^j$. For $j=0$ use the empty product. Since
\[
 P_{i+1}-P_i=P_i\{(4i+1)/a+(4i^2+2i)/a^2\},
\]
telescoping with $\rho=0.79$ gives
\[
 |P-S|\le 1.28\left(2^{-l}+\sum_{i\ge0}\rho^i
 \left(\frac{4i+1}{600}+\frac{4i^2+2i}{600^2}\right)\right)<0.17.
\]
Here $\sum_{j>i}2^{-j}=2^{-i}$ and the three geometric sums are $1/(1-\rho)$, $\rho/(1-\rho)^2$ and $\rho(1+\rho)/(1-\rho)^3$.
Since $|S|\ge1/\cosh(\pi/(2\sqrt2))>0.59$, we have $|1/P|<2.5$. For $g_j=[z^j]P^{-2}$ Cauchy's estimate gives $|g_j|\le6.25\cdot2^j$. At the real point $1/4$ we have $P(1/4)^{-2}\ge(\sqrt2+0.17)^{-2}>0.39$. Convergence of the full series $F$ is never required.

\subsection{Main term and error bounds}
Since $2(l+1)>n$, terms containing $(F-P)^2$ in formal inversion cannot affect degree $n$. Thus exactly
\[
 \frac{[z^n]F^{-1}}{f_n}
 =\frac{[z^n]P^{-1}}{f_n}-\sum_{j=0}^{n-l-1}g_j R_j,
 \qquad R_j=f_{n-j}/f_n .\tag{B.1}
\]
Compare the sum with $\sum_{j\ge0}g_j4^{-j}=P(1/4)^{-2}$.
\sub{The tail starting at $j=13$}
For $1\le j\le n-l-1$ we have $2j\le n-1$. The indices of $P_n/P_{n-j}$ run from $2n-2j$ through $2n-1$. Pair the outside factors inwards. The first product is at least $1.5\cdot(2-1/a)$ and all subsequent products are at least as large since each pair has constant sum. The ratio $c_{n-j}/c_n$ is below $1.001$. Hence $R_j\le0.34^j$. The two tails together contribute less than
\[
 6.25\left(\frac{0.68^{13}}{1-0.68}+\frac{0.5^{13}}{1-0.5}\right)<0.132 .
\]
\sub{The first twelve ratios}
For $1\le j\le12$ write $1+i/a=2(1+(i-a)/(2a))$. The indices $i$ lie in $[a-2j,a+2]$. Positive terms in the logarithm of the normalized product sum to at most $3/(2a)$. The sum of the absolute values of negative terms is at most
\[
 \sum_{h=1}^{2j}\frac{h}{2(a-j)}=\frac{j(2j+1)}{2(a-j)}.
\]
Here we used $-\log(1-x)\le x/(1-x)$. The contributions have opposite signs, so we take the larger bound. The secant coefficient estimate gives $|\log(c_{n-j}/c_n)|<10^{-100}$. Thus $|\log(4^jR_j)|\le 1.51j^2/588<0.38$. Since $|e^x-1|\le1.5|x|$ for $|x|\le0.38$, the error contribution is at most
\[
 6.25\cdot1.5\cdot1.51\sum_{j\ge1}j^2 2^{-j}/588<0.145.
\]
At $j=0$ there is no error. Finally $\log P_n\ge a\int_0^1\log(1+x)\,dx-\log2=a(\log4-1)-\log2$ by comparison with a Riemann sum. Thus $f_n/2^n>10^8$ for $a\ge600$. The first term of (B.1) has modulus below $2.5\cdot10^{-8}$. Since $0.39>0.132+0.145+2.5\cdot10^{-8}$ we have $[z^n]F^{-1}<0$, so $b_n\ne0$.

\clearpage\subsection{Finite verification and reproducibility}

We check each required $b_n$ in a residue ring. The following code uses only the Python 3.9 standard library and also runs on later versions.
\begingroup\small\begin{verbatim}
from math import comb
M = 1000000007
E = [1]
for j in range(1,302):
    E.append(-sum(comb(2*j,2*i)*E[i] for i in range(j)) % M)
for start, step in [(1,2), (2,4)]:
    count = 0
    for s in range(start,601,step):
        n = s//2 + 2
        a = [comb(s+2*j,2*j)*E[j] % M for j in range(n+1)]
        b = [1]
        for i in range(1,n+1):
            b.append(-sum(a[j]*b[-j] for j in range(1,i+1)) % M)
        if b[-1] == 0:
            raise ArithmeticError(s)
        count += 1
    print(count)
\end{verbatim}
\endgroup
The outputs are 300 and 150. The recurrence for $E$ follows from $\cosh t\operatorname{sech}t=1$ and that for $b$ from $A(z)B(z)=1$. Each nonzero residue certifies a nonzero integer coefficient. The modulus need not be prime.
\sub{Additional checks}
A second computation modulo $2^{31}-1$ used the derivative polynomials $P_j$ defined by $(d/dt)^j\operatorname{sech}t=\operatorname{sech}t\,P_j(\tanh t)$. Then $P_0=1$, $P_{j+1}=(1-x^2)P'_j-xP_j$ and $E_{2j}=P_{2j}(0)$. All 450 residues were again nonzero. For masses $0,1/2,5/3,9/32$ the first 30 level-one coefficients in each case were also checked by exact determinants. These checks are independent of the finite verification required in the proof. The ancillary files \texttt{finite.py}, \texttt{confirm.py} and \texttt{check\_odd\_tail.py} require only the standard library. Run them with assertions enabled.
\section{Generating functions and the Nielsen beta function}
\begin{corollary}For all positive integers $s,h,b$ and every complex sequence $u_n$ agreeing with $a_{hn+b}(L_s)$ at every sufficiently large defined index, $U(z)=\sum_{n\ge0}u_nz^n$ is not D-finite. In particular $U(z)$ is transcendental over $\C(z)$.\end{corollary}\begin{proof}A nonzero linear differential equation with polynomial coefficients for $U$ yields a nonzero polynomial recurrence by extracting coefficients. Indeed, terms $z^i(d/dz)^j$ of a fixed shift $j-i$ yield polynomials of distinct degrees $j$. This contradicts Theorem 1. If $U$ were algebraic, implicit differentiation of its separable minimal polynomial would put every derivative in the finite extension $\C(z,U)$, giving such a differential equation.\end{proof}\sub{Special-function interpretation}
Let $\beta(x)=\int_0^\infty e^{-xt}/(1+e^{-t})\,dt$ for $x>0$. As $z\to+\infty$,
\[
 \frac{2(-1)^s z^s}{s!}\,\beta^{(s)}(z+1/2)
 =\frac{z^s}{s!}\int_0^\infty e^{-zt}t^s\operatorname{sech}(t/2)\,dt
 \sim\sum_{i\ge0}\frac{L_s(x^i)}{z^{i+1}}.
\]
Expand the hyperbolic secant at zero with a remainder of fixed order and bound the integral outside a neighborhood of zero exponentially. The corollary concerns a formal series of continued fraction coefficients. It makes no claim about the arithmetic nature of individual values of the Nielsen beta function.
\section*{Disclosure}
ChatGPT was used in developing arguments, writing and checking code, and drafting and translating the manuscript. The work has not undergone independent external peer review.

\end{document}